\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.13in,headheight=14pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,fancyhdr}
\definecolor{ink}{RGB}{18,71,88}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Dylan Souvage},pdftitle={Finite and asymptotic bounds for permutation-invariant qubit codes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\overline{\mathbb F}_{29}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\X}{\mathsf X}
\newcommand{\Y}{\mathsf Y}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\GZ}{\textup{GZ}}
\newcommand{\TT}{T_\circ}

\newcommand{\vphi}{\varphi}
\newcommand{\om}{\omega}

\newcommand{\bm}{\bar m}

\newcommand{\proofend}{\hfill$\square$}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{ink}\sffamily QUANTUM INFORMATION \quad $\cdot$ \quad 6 JANUARY 2027}\\[1.6em]
{\LARGE\bfseries Finite and asymptotic bounds for\\[.25em] permutation-invariant qubit codes}\\[1.1em]
{\large Dylan Souvage}\\[.4em]
{\small School of Information, University of California, Berkeley\\
\href{mailto:dsouvage@berkeley.edu}{\texttt{dsouvage@berkeley.edu}}}
\end{center}
\begin{abstract}
Grishin and Zabokritskiy construct two-dimensional permutation-invariant
qubit codes of length $3t(t+1)+1$ correcting $t-O(t/(\log t)^{1/5})$ arbitrary
errors. Assuming their pilot separation computation, we improve the
exponent to $3/11$ and obtain the same rate at all physical lengths.
We retain their pilot over $\F_{29}$ and enlarge the residue group
to a power of 29. A bound for a periodic integral gives a small
surplus of columns. We then compare two ranks, one over a rational
function field and one on polynomial inputs of bounded degree.
Their differences satisfy a conservation law. This lets us discard
sources with high losses and still meet every demand. Even translations
of a dependence would then violate a dimension bound in one class.
The proof gives explicit sufficient thresholds, far beyond practical
lengths. The leading coefficient remains three. Separately, using
their short-code certificates, we improve the guarantee for every
positive $t$ from $\lceil9t/10\rceil$ to $\lceil269t/298\rceil$.
The finite argument uses unequal spacings and an estimate for a
divided difference in terms of a point probability.
\end{abstract}

\section{Result and dependence on earlier work}

A code here is a two-dimensional subspace of $\operatorname{Sym}^{N}(\C^2)$.
Write $r(N)$ for the largest number of arbitrary errors on unknown sites
that such a code can correct. Equivalently, every operator supported on
at most $2r$ sites must compress to a scalar on the code
\cite{kl}. The length question in Physics Commons PC-91651 \cite{pc}
asks for the sharp leading constant. Grishin and Zabokritskiy
\cite{gz}, abbreviated \GZ, give an upper constant of three. We address
the convergence rate in their Section 6. In particular, our
bound reduces the number of extra physical qubits needed above
$3k^2$ in that existence theorem. It does not give a new lower
bound. The two results in this paper have separate computational
inputs.

\begin{theorem}\label{th:main}
Assume the computational inputs to Proposition S27 of \GZ.
Write $B(x)=\max\{4\cdot10^{16},24x\}$. Let $x,t$ be integers with
$x\ge1000$ and
\begin{equation}\label{eq:threshold}
 \log_2 t\ \ge\ 1.2\cdot10^{22}B(x)x^{8/3}.
\end{equation}
Then at length $N=3t(t+1)+1$ one can correct at least
$\floor{(1-76/x)t+1/2}$ arbitrary errors. In particular,
\[
 r(N)\ \ge\ \sqrt{N/3}-O\bigl(\sqrt N/(\log N)^{3/11}\bigr)
 \quad\text{as $N\to\infty$ through all integers.}
\]
The minimum length for $k$ errors is at most
$3k^2+O(k^2/(\log k)^{3/11})$.
\end{theorem}

Whether the leading constant is sharp and whether one can correct
all $t$ errors at this length for arbitrarily large $t$ remain open.

All references of the form S27 refer to the supplement of \GZ, version 1.
We use its pilot separation result as a theorem, including its hypotheses
(CF2)--(CF7). We regenerated the $1\,548\,360$ classifications using the authors'
version-1 programs in full mode. The counts were $1\,406\,913$,
$138\,587$, $2\,857$ and $3$ and the classification digest matched.
We also matched every classification with a second arithmetic
implementation, retaining the authors' case generation, covering
data and reduction to finite tests. This is a computational replication
with those shared dependencies. Our short boundary-arc and prime checks
are separate. We use the mechanisms of S14, S16 and S21, then
adapt the lifting and correction in S43--S47. We use Corollary 42
of \GZ{} for the final transfer.

\paragraph{Why compare two ranks?}
The method of S24--S36 uses $O(x^2)$ horizontal classes to
balance the pilot at arbitrary shifts. We use $C=x$ horizontal
classes and $n\asymp x^{2/3}$ residue cosets. The loss in S16(b)
is proportional to the number of classes. It is tempting to use
the full rank at one evaluation to infer full rank on inputs with
a degree bound. Even multiplication by $z$ on polynomials shows
the endpoint problem with this inference.

Lemma~\ref{lem:account} instead keeps track of two maps throughout
the diagonal elimination. A source with a large difference between
the two available dimensions can be removed because the total
difference is controlled and the pilot has spare columns.
In the application we need a small annihilator in each class only
after taking successive limits of the original relation. This makes
$2H=O(x)$ physical grades per block sufficient, independently of
the number of classes. With the enlarged modulus $P=29n$, insertion
modulus $b=O(x)$ and $L\asymp bHC$, the logarithm of the final period
is $O(PL)=O(x^{11/3})$.

\section{A uniform estimate for a family of class points}
\label{sec:balance}
Write $p=29$, $\lambda=7/p$, $C_*=3\pi/8$ and
\[
 Q^2=\frac{2}{1+\sqrt{1-4C_*^2\lambda^2}},\qquad
 \TT(z,y)=(z/Q,C_*Q(y-\lambda z)).
\]
For $|z|\le Q$ put $\varrho(z)=\sqrt{1-z^2/Q^2}/(C_*Q)$.
The squared half-width of the corresponding vertical interval, in units
of $1/p$, is
\begin{equation}\label{eq:chord}
 p^2\varrho(z)^2=49+\beta(1-z^2),\qquad
 503.1740006<\beta=\frac{p^2}{C_*^2Q^4}<503.1740007 .
\end{equation}
We use S3 and S5 throughout. In particular $1.0475<Q<1.0476$,
$|\TT(z,y)|\le |z|+1.235|y|$, and $|\TT(z,y)|<1$ implies $|y|<.85$.
Let $1/\kappa$ be the contact parameter from S5, i.e., the root
$\alpha\in(0,.07)$ of $p(2\varrho(1-\alpha)+\varrho(1-2\alpha))=25$.
With $\om=9-p\varrho(1-1/\kappa)$ set
\[
 d=\lambda+\kappa\om/p,\quad A_0=2\kappa+d,\qquad
 \xi=\frac{p(A_0-\lambda)}{2\kappa}=p+\om/2.
\]
Here $64.29856<\kappa<64.29858$, $.966976542<\om<.966976543$,
and $130<A_0<132$.

At $(u,v)\in[0,1)^2$ let $N(u)$ count integers $j\ge0$ with
$j+u<\kappa$. The pilot list $\Lambda(u,v)$ consists of triples
$(j,a,o)$ with such $j$, $a,o\in\Z$ not both even, and
\begin{equation}\label{eq:pilot}
 |z+a|<Q,\qquad |2v+o+j\om-7a|<p\varrho(z+a),
 \qquad z=(j+u)/\kappa.
\end{equation}
Writing $o=pc+2r$ uniquely with $0\le r<p$ recovers the label
$(a,c)$ and residue $r$ in S6. This is a positive row for even $o$
and a negative row otherwise. The scalar column surplus in S10 is
\[
 \phi(u,v)=4pN(u)-2|\Lambda(u,v)|,\qquad
 \int_{[0,1)^2}\phi=0 .
\]

\begin{lemma}\label{lem:discrep}
For every real $Y$ and every integer $n\ge1$,
\[
 \left|\frac1n\sum_{h=0}^{n-1}
 \int_0^1\phi(u,\{\xi u+h/n+Y\})\,\dd u\right|
 \le 1560\,n^{-3/2}.
\]
Here braces denote fractional part.
\end{lemma}
\begin{proof}
Compare the expression with its average in $Y$ over a period. The
height term cancels. Unfold the row integral by writing $u=\kappa z-j$.
The successive intervals cover $[0,1)$, with Jacobian $\kappa$.
We may remove the braces at the cost of translating $o$ by an even
integer. As $2\xi-\om=2p$, the dependence on $j$ also disappears
by an even translation. For each $a=-2,-1,0,1$ and each allowed
parity $e$ of $o$, the count at $z$ is now that of integers in
an open interval with endpoints
\[
 f_\pm(z)-h/n-Y,\qquad
 f_\pm(z)=\frac{7a-e}{2}-\frac{p(A_0-\lambda)}{2}z
                    \ \pm\ \frac{p}{2}\varrho(z+a).
\]
Use only $z\in[0,1)$ with $|z+a|<Q$. Except on a null set the
count is the difference of the floors of the upper and lower endpoints.
Subtracting its mean replaces each floor by its periodic part
$b(t)=\floor t-t+1/2$.

On this interval $f_\pm''$ has fixed sign and modulus at least
$\beta/(2\sqrt{49+\beta})>10$ by \eqref{eq:chord}.
For any nonzero integer $m$, the subinterval $|f_\pm'|<|m|^{-1/2}$
has length at most $.2|m|^{-1/2}$. On each of the at most two
remaining intervals, integration by parts bounds the integral of
$\exp(2\pi\ii m f_\pm)$ by $1/(\pi\sqrt{|m|})$, since $1/f_\pm'$
is monotone of one sign. Endpoint singularities are handled by
truncation and a limit. Thus the whole integral is at most
$|m|^{-1/2}$ in modulus.

Apply this estimate first to the Fej\'er sums of $b$. These are
uniformly bounded and converge except at jumps, which have null
preimages here. Averaging over $h$ retains only multiples of $n$.
The Fourier coefficients have absolute value $1/(2\pi|m|)$ at
nonzero frequency. By bounded convergence the integrated error for
each endpoint is at most
$n^{-3/2}\sum_{r\ge1}r^{-3/2}/\pi<n^{-3/2}$.
There are six parity progressions, two endpoints each, and a factor
$2\kappa$ in the surplus. Since $24\kappa<1560$, this proves the claim.
\end{proof}

\begin{lemma}\label{lem:gain}
Let $x\ge1000$ be an integer, $C=x$, $n\ge 10^4 x^{2/3}$ an integer.
For every real $y$ there are $0<u_*<1$ and $|\delta_{lh}|<4/x$
for $0\le l<C$, $0\le h<n$, such that, with
\begin{align}
 u_l&=(l+u_*)/C,\qquad
 V_{lh}=\xi u_l+h/n+py/2,\qquad N_{lh}=\floor{V_{lh}},\notag\\
 v_{lh}&=V_{lh}-N_{lh}+\delta_{lh}\in(0,1), \label{eq:class}
\end{align}
all ordered pairs of the $(u_l,v_{lh})$ avoid the exceptional set
of S27, and $\sum_{l,h}\phi(u_l,v_{lh})\ge Cn/(250x)$.
\end{lemma}
\begin{proof}
First take zero adjustments and average the normalized surplus
over $u_*$. Averaging also over $l$ amounts to integration in $u$.
By Lemma~\ref{lem:discrep} the mean is at least $-.00156/x$.

On $I=[.033,.035]$ use the upper boundary of $(j,a,o)=(0,0,23)$,
\[
 v_0(u)=\big(p\varrho(u/\kappa)-23\big)/2 .
\]
Here $.24918<v_0<.24920$ and no other boundary is within $.003$
vertically. The following details specify the small rational check of
this assertion in \texttt{checks.py}. Enclose $\kappa,\om,\beta$ in the
closed intervals above. For $j=0,\ldots,64$, $a=-2,-1,0,1$, enclose
$z=(j+I)/\kappa+a$ and $T=49+\beta(1-z^2)$ by interval arithmetic.
All $j$ obey the height condition throughout $I$. Each $T$ is either
strictly negative or strictly positive. For the latter, bound
$\sqrt T$ by rounding the two endpoints outwards to $10^{-12}$.
For each sign the interval
\[
 \pm\sqrt T-j\om+7a-2[.24918,.24920]
\]
has distance greater than $.006$ from every allowed integer $o$,
apart from $23$ for the indicated upper boundary.
Differentiating \eqref{eq:chord} gives $28<|(v_0-\xi u)'|<31$ on $I$.

The range of $v_0-\xi u$ has length at least $.056$.
Even omitting $2/x$ at both ends, it contains at least $.05n$
points $py/2+h/n+\Z$, counted over all $h$. For each such point
the unadjusted sample with this $h$ lies strictly between
$v_0(u)-2/x$ and $v_0(u)$ on an interval of length at least
$2/(31x)$. These intervals are disjoint for a given $h$.
Increase each of these samples by $3/x$. It stays in $(0,1)$ and
loses exactly one row. The gain in the mean surplus is at least
$.05\cdot4/(31x)>.006/x$.

Since $.006-.00156>.004$, a positive measure set of $u_*$
gives the stated surplus.
We may exclude all endpoint coincidences, grid wraps and height
changes, which have measure zero. By S20 the forbidden pairs are
covered by the pairs with at least one point in an individual null
set. By Fubini, almost every $u_*$ gives a null vertical section
at every $u_l$. Choose such a $u_*$ in the positive set and adjust
the samples independently, within their open cells, to avoid these
sections. The original integers $N_{lh}$ are retained.
\end{proof}

\section{Controlling the loss in each class}\label{sec:account}

This section is independent of the geometry. It gives a version of
the diagonal argument of S14 for polynomial matrices applied to
vectors of bounded degree. The distinction between the two ranks
below is essential. A map can already be onto over a rational
function field and still gain rank on bounded-degree inputs.

Let $k$ be an infinite field, $F=k(z)$ and $P_j=k[z]_{<j}$.
Let $\mathcal I$ be a finite abelian group of size $n_0$. At each
$s\in\mathcal I$ the domain and target have respective dimensions
$a_s,b_s\le D_*$. Take positive integers $D_*,x,H$ with $D_*x\ge5$
and suppose
\begin{equation}\label{eq:spare}
 S=\sum_s(a_s-b_s)\ge\frac{n_0}{250x},\qquad H\ge2001D_*^2x.
\end{equation}
All matrices below have entries in $k[z]$ of degree at most two. Let
$A$ be block diagonal, with blocks $A_s$. For each $d\in\mathcal I$
allow a $k$-space of variations $E$ supported at the pairs
$s\to u=s+d$. Their blocks $E_{us}$ can be correlated. Suppose
that for each pair the variations separate the kernels at $z=1$,
meaning that
\begin{equation}\label{eq:separate}
 0\ne f\in\ker A_s(1),\quad 0\ne g\in\ker A_u(1)^{\mathsf T}
 \quad\Longrightarrow\quad
 \exists E\quad g^{\mathsf T} E_{us}(1)f\ne0 .
\end{equation}
Use the finite map from $\bigoplus_s P_{H-2}^{a_s}$ to
$\bigoplus_u P_H^{b_u}$. Its outputs are ordinary polynomials with
no truncation.

\begin{lemma}\label{lem:account}
There is a finite list of allowed variations $E_1,\ldots,E_T$,
each on a single diagonal, and subspaces $Y_u\subseteq P_H^{b_u}$
of codimension less than $H/2$, with the following property.
Put
\[
 M=A+t_1 E_1+t_1t_2 E_2+\cdots+t_1\cdots t_T E_T
\]
over $k(t_1,\ldots,t_T)$. If a row functional annihilates the
finite map $M$, then its successive reductions at $t_1=0,\ldots,t_T=0$
annihilate $\bigoplus_u Y_u$. At each reduction one may first
multiply the functional by any scalar making its entries regular
there. This includes the possibility of a zero reduction.
\end{lemma}

\begin{proof}
Condition~\eqref{eq:separate} holds over $F$ for the polynomial
matrices. Otherwise normalize each of the two bad vectors separately
by a power of $z-1$ to have a nonzero reduction at 1. This would
contradict the condition over $k$.

\paragraph{Two maps at once.}
At a source $s$ keep a space $L_s\subseteq F^{a_s}$ and a
$k$-space $X_s\subseteq P_{H-2}^{a_s}$, initially the two kernels
of $A_s$. At a target $u$ keep spaces $B_u\subseteq F^{b_u}$ and
$Y_u\subseteq P_H^{b_u}$, initially the two images. Write
$\ell_s=\dim_F L_s$ and $r_u=\operatorname{codim}_F B_u$.
We maintain $X_s\subseteq L_s$ and $Y_u\subseteq B_u$ under the
natural inclusion of polynomial vectors into rational ones.

Given a diagonal $d$, choose $E$ on it so that for every $s\to u$
the induced rational map from $L_s$ to $F^{b_u}/B_u$ has rank
$e=\min(\ell_s,r_u)$. To see existence, recall that $L_s$ only
shrinks and $B_u$ only grows. Thus any right kernel vector and
left annihilator witnessing a rank shortfall are still separated.
In bases exposing a maximal invertible minor of the current map,
a variation pairing these two vectors gives a larger minor with
nonzero linear coefficient in the perturbation. Hence maximal
possible rank is attained. Finitely many such nonvanishing
conditions over $F$ hold simultaneously for a choice of the
parameters in $k$, since $k$ is infinite.

Use the old spaces on the right in all four updates
\begin{align*}
 B'_u&=B_u+E_{us}L_s,&
 L'_s&=\{f\in L_s:E_{us}f\in B_u\},\\
 Y'_u&=Y_u+E_{us}X_s,&
 X'_s&=\{f\in X_s:E_{us}f\in Y_u\}.
\end{align*}
The inclusions are preserved. Both $\ell_s$ and $r_u$ fall by $e$.
The finite updates are made even when $r_u=0$.

\paragraph{Dimension accounting.}
Define
\[
 \alpha_s=H\ell_s-\dim_k X_s,\qquad
 \beta_u=H\dim_F B_u-\dim_k Y_u .
\]
Both numbers are nonnegative. Projection to a suitable set of
$\ell_s$ coordinates is injective on $L_s$, hence on $X_s$, and
each polynomial coordinate has at most $H$ coefficients. The same
argument applies to $B_u$. Initially
$\alpha_s+\beta_s=2a_s$ by rank-nullity. Each paired update preserves
$\alpha_s+\beta_u$. Indeed $\dim_k X_s$ falls by exactly the increase
in $\dim_k Y_u$, and likewise over $F$.

Put $k_*=500D_*x$. Before each round, whenever $\ell_s>0$ and
$\alpha_s\ge k_*\ell_s$, set $L_s=X_s=0$. Record the total
rational dimension discarded this way as $Q_0$. Then
\[
 \sum_s\alpha_s+\sum_u\beta_u+k_*Q_0\le2D_*n_0,
 \qquad Q_0\le n_0/(250x)\le S .
\]
Consequently $\sum_s\ell_s=\sum_u r_u+S-Q_0$. If any $r_u>0$,
some live source remains. Select a diagonal joining such a pair.
The sum of the $r_u$ strictly decreases, so the process terminates.

At a fixed target $u$, no update with $e=0$ increases $\beta_u$.
If $e>0$, its increase is at most $\alpha_s<k_*\ell_s$.
Except possibly at its last positive update, that target consumes
the whole $\ell_s$. The sum of these earlier amounts is at most
$b_u$, and the last source has $\ell_s\le D_*$. Hence at termination
\[
 \operatorname{codim}_k Y_u=\beta_u\le2D_*+2D_* k_*<H/2.
\]
Discarding a source never removes any earlier target tests.

\paragraph{Reduction of a relation.}
Let $X^j,Y^j$ be the direct sums of the finite spaces after round $j$,
with any deletions for the next round included. Stage zero uses $Y^0=\operatorname{im} A$ and
$X^0=\ker A$ for the finite map. No first-round deletion is possible
since $\alpha_s\le 2D_*<k_*$ initially. Single diagonals give
\[
 Y^j=Y^{j-1}+E_j X^{j-1},\qquad E_j X^j\subseteq Y^{j-1},
 \qquad X^j\subseteq X^{j-1}.
\]
In particular $Y^j$ splits as a direct sum by target, since
each target receives only one source. Put $M_T=E_T$ and
$M_j=E_j+t_{j+1}M_{j+1}$ for $j<T$. Reducing a functional on
$A+t_1M_1$ gives annihilation of $Y^0$ and of $M_1 X^0$.
For the latter test, divide by $t_1$ before reducing since $A X^0=0$.

After reduction at $t_j=0$, suppose the functional annihilates
$Y^{j-1}$ and $M_j X^{j-1}$. On $X^j$ it already annihilates
$E_j X^j$, so subtraction and division by $t_{j+1}$ give
annihilation of $M_{j+1}X^j$. Reducing at $t_{j+1}=0$ now preserves
that condition and gives annihilation of $Y^j$.
At the last stage $M_T=E_T$ already gives the remaining tests.
When $T=0$ the assertion follows directly from $Y^0=\operatorname{im} A$
for the finite map.
\end{proof}

\section{From the pilot to a longer cyclic residue group}

\subsection{Parameters}
Use $x$ as in Theorem~\ref{th:main}. Set
\[
 C=x,\qquad D_*=12000,\qquad H=2001D_*^2x .
\]
Let $n$ be the least power of 29 at least $10^4x^{2/3}$ and
$P=pn$, so $P<841\cdot10^4x^{2/3}$.

Choose a prime $b$ for which $29$ has multiplicative
order at least $2^{51}$, with
\begin{equation}\label{eq:prime}
 3x\le b\le B(x)=\max\{4\cdot10^{16},24x\}.
\end{equation}
For $x<10^{31}$ take the first $b\ge3x$ in the following list
of $a\,2^j+1$, specified by the pairs $(a,j)$.
\[
\begin{array}{rrrrr}
(17,51)&(135,51)&(57,55)&(95,57)&(75,60)\\
(27,64)&(33,66)&(125,67)&(39,71)&(127,72)\\
(495,73)&(233,77)&(37,82)&(137,83)&(495,84)\\
(81,89)&(33,93)&(117,94)&(57,98)&(227,99).
\end{array}
\]
The first is from S24. Successive ratios are at most eight and
the last exceeds $3\cdot10^{31}$. In each case repeated squaring
gives $29^{(b-1)/2}\equiv-1\bmod b$. Every prime divisor thus
has order of $29$ divisible by $2^j>\sqrt b$, so $b$ is prime.
The checks are included in \texttt{checks.py}.

For $x\ge10^{31}$ use the following product argument.
The product of primes other than $29$ of smaller order divides
$\prod_{j=1}^{2^{51}}(29^j-1)$, whose base-two logarithm is below
$5\cdot 2^{51}(2^{51}+1)/2<1.3x$. The product of the primes up to
$3x$ is below $2^{12x}$, by grouping them into
$(2^{i-1},2^i]$ and using divisibility by
$\binom{2^i}{2^{i-1}}$ in each interval. On the other hand
$\binom{24x}{12x}\ge 2^{24x}/(24x+1)$. A prime $r$ occurs with
exponent at most $\floor{\log_r(24x)}$, by the factorial valuation
formula. Repetitions therefore contribute at most
$(24x)^{\sqrt{24x}}<2^x$. Comparing these estimates gives the prime.

Put $W_0=4H(C\kappa-10)$. Choose an even integer $M$ coprime to
$P$, congruent to $-15n$ modulo $b$, at distance at most $4b$ from
$P(W_0-A_0)$. Of two successive candidates at spacing $2b$, at most
one is divisible by $29$. Take $L$ a nearest odd integer to
$b(M/P+A_0)$ and put
\begin{equation}\label{eq:parameters}
 k=P,\quad m=-M,\quad w=L/b,\quad D=kw+m,\quad
 h_0=\floor{(w+1)/2},\quad U=PL .
\end{equation}
The real numbers $w$ and $D$ need not be integers. Directly,
\begin{align}
 |w-W_0|&\le 4b/P+1/b<H,\quad
 |D/P-A_0|\le1/b,\quad 255HC<w<260HC,\label{eq:bounds}\\
 \frac{h_0}{2H}&< C\kappa-9,\quad .99<\frac{M}{Pw}<1,\quad
 \frac{|m|}{L}<\frac P b,\quad U>1000 .\notag
\end{align}
In particular $PH\ge29\cdot10^4\cdot2001D_*^2 x^{5/3}>8B(x)$,
which controls rounding uniformly down to $x=1000$. Thus
\begin{equation}\label{eq:U}
 U<260PbHC<6.31\cdot10^{20}B(x)x^{8/3}.
\end{equation}

\subsection{The physical lists and the lag spaces}
We give the details of the change to S29--S36, since the classes
are now indexed by two cyclic groups. Work over $\K$.
For shift $y\in\R$ retain the triples $(j,a,o')$ with $1\le j\le h_0$,
$a,o'$ integers not both even, and
\begin{equation}\label{eq:phys}
 \left|\TT\left(a+\frac{2j}w,\ \frac{o'}P+\frac{2Dj}{Pw}+y\right)\right|
 \le R=1-50/x.
\end{equation}
Write $o'=Pc'+2r_{\rm ph}$, $0\le r_{\rm ph}<P$, and let
$\delta=(-1)^{c'}$. At lag $K\ge0$ use the two delays
$2HK+1,2HK+3$. The positive mask at $K$ consists of all residues
$r_{\rm ph}$ occurring in \eqref{eq:phys} with $y=0$, $\delta=1$
at either of the two delays. Define the negative mask likewise.
Delays above $h_0$ impose no condition.

Let $\mathcal P_K$ be the functions on $\Z/P$ vanishing on the positive
mask and of degree at most 13 in $r$ on each coset $h+nr$, $0\le h<n$,
$r\in\F_{29}$. Let $\mathcal C_K$ consist of arbitrary functions
vanishing on the negative mask if $K>(h_0-2)/(4H)$, and only the
zero function otherwise. Two functions of the first type, even at
different lags, have zero convolution. Indeed at fixed output, for
each pair of contributing cosets the argument of the second function
is a constant minus $r$, including the carry. Summing a polynomial
of degree at most 26 over $\F_{29}$ gives zero.

\subsection{Virtual blocks and their positions}
Choose the data of Lemma~\ref{lem:gain} separately at each shift.
Use blocks $i=Cj_v+l$ with $j_v\ge0$, $0\le l<C$,
$j_v+u_l<\kappa$. They form a prefix starting at zero, of size
$n_v=\sum_l N(u_l)\le C\kappa+1$. We write $n_v$ for this count
at the shift in question and use $C\kappa+1$ as a common bound.
Every physical grade has the form $j=2Hi+a'$, $1\le a'\le 2H$,
in this prefix by \eqref{eq:bounds}.

At block $i$ and residue $r_{\rm ph}=h+nr'$ the class is $(l,h)$.
Declare $(a,o')$ a virtual row if the following ordinate $o$ gives
a row $(j_v,a,o)$ in $\Lambda(u_l,v_{lh})$.
\begin{align}
 o&=(o'-2h)/n+2p j_v+2N_{lh},\label{eq:ord}\\
 \Omega_{i,h}&=no-o'=2Pj_v+2nN_{lh}-2h .\notag
\end{align}
As $(c',r')$ vary this is a bijection onto the integers. It
preserves parity and sends $r'$ to $r'+N_{lh}$ modulo $p$.
The two coordinates before adding the abscissa label satisfy
\begin{align}
 \frac{j_v+u_l}{\kappa}&=\frac{i+u_*}{C\kappa},\notag\\
 \frac{d j_v+\lambda u_l}{\kappa}+\frac{o+2v_{lh}}p
 &=A_0\frac{i+u_*}{C\kappa}+\frac{o'}P+y+\frac{2\delta_{lh}}p .
 \label{eq:position}
\end{align}
In particular the large integer part of the winding cancels exactly.

To compare lags from class $(l,h)$ to $(l',h')$, take
$K=Cj_0+l'-l$ and set
$d_h=h'-h$, $d_N=N_{l'h'}-N_{lh}$,
$d_v=\delta_{l'h'}-\delta_{lh}$. For a large residue $s'$ congruent to
$d_h$ modulo $n$ the corresponding pilot residue is
\begin{equation}\label{eq:carry}
 s\equiv (s'-d_h)/n+d_N\pmod p .
\end{equation}
The pilot abscissa is $K/(C\kappa)$. With representatives fixed as
above, the pilot ordinate before adding a label is
\begin{equation}\label{eq:diff}
 \frac{d j_0+\lambda(u_{l'}-u_l)}{\kappa}
 +\frac{2(s+v_{l'h'}-v_{lh})}{p}
 =\frac{A_0K}{C\kappa}+\frac{2s'}P+\frac{2d_v}p+2b_1
\end{equation}
for some integer $b_1$. This follows from \eqref{eq:class} and
\eqref{eq:carry}, with $d_h$ signed. Thus the pilot label ordinate
may be taken as $c'-2b_1$.

We record a uniform error estimate for both comparisons. In
\eqref{eq:position} the difference between $2j/w$ and the first
coordinate is less than $.2/x$. Indeed $|w/(4H)-C\kappa|<11$,
$2j/w\le 1+1/w<1.01$, and $|a'/(2H)-u_*|\le1$, so the error is at
most $(1+11\cdot1.01)/(C\kappa)$. This calculation also applies at
$2HK+1,2HK+3\le h_0$ with $u_*=0$ for the lag comparison. In both
cases the vertical difference after matching labels is bounded by
\[
 132\cdot .2/x+1.01/b+16/(px)<28/x.
\]
The $\TT$-norm of the error is less than $50/x$. Thus all physical
rows belong to their virtual lists, and each masked lag has the
corresponding pilot sign in the open disc of S11. In the latter
assertion the shift has cancelled.

\subsection{Rank in the enlarged group}
Let $u$ now denote a primitive $2b$-th root in $\K$ and put
$V=u^z$ for $0<|z|\le(b-1)/2$. The order of $V$ is divisible by $b$,
so $V^n$ has degree at least $2^{51}$ over $\F_{29}$.
Also $V^M=\pm(V^n)^{-15}$, and $G=V^{2k}$ has $G^2\ne1$.

Use the frozen matrix S15 with $P$ residues, the virtual lists,
weights $V^{Ma+o'}$ and four lag coefficients at $K$ in
$\mathcal P_K^2\oplus\mathcal C_K^2$. More explicitly, write the two
input vectors at $(i,r_{\rm ph})$ as $Z,W\in\K^2$, let $S$ interchange
their two scalar components within a vector and put
$\Gamma=\operatorname{diag}(1,-1)$. For the positive sign use $Z'=Z$
and the pair of positive coefficient sequences $(E,F)$. For the
negative sign use $Z'=\Gamma Z$ and the negative pair. The two
outputs are the components, at the specified block and residue, of
\[
 V^{Ma+o'}(Z'+E*SZ')+W+F*SW ,
\]
where the products are convolutions over lags and residues and the
weight is that of the target. Inputs before the first block are zero.

\begin{proposition}\label{prop:frozen}
The frozen matrix has a base diagonal by class $(l,h)$,
with variations on single diagonals separating the right and left
kernels of every pair of base blocks.
\end{proposition}
\begin{proof}
Use the pilot parameters $(V^M,V^n)$ with the fixed polynomials of
S27. Substitute $V^{\Omega_{i,h}}Z$ for the first vector and reindex
both inputs by the pilot residues of \eqref{eq:ord}. Then the
own-site weight becomes $V^{Ma}(V^n)^o$.

For the diagonal base in S14 take only lags $Cj_0$ and the residue
coset zero. On this coset take the two pilot base polynomials at
$j_0$ with the first multiplied by $V^{2Pj_0}$, and set the negative
coefficients to zero. Equations \eqref{eq:carry} and \eqref{eq:diff}
show admissibility. The factor is exactly
$V^{\Omega_{\rm target}-\Omega_{\rm source}}$. Thus this base acts
as the original pilot simultaneously within each class.

For an admissible move in S11 between a given ordered pair of classes
use lag $K=Cj_0+l'-l$, supported on the coset $d_h\bmod n$. Pull
back its coefficient by \eqref{eq:carry}, and in the first channel
only multiply by
\[
 V^{2Pj_0+2n d_N-2d_h}
   =V^{\Omega_{\rm target}-\Omega_{\rm source}}.
\]
This is independent of the source block within the class.
The coefficient for a positive move is still polynomial of degree
at most 13 on the coset. For a negative move one uses a single
residue and $K>C\kappa/2>(h_0-2)/(4H)$. Both kinds of move have
$K>0$, and a nonzero action requires $K<n_v$. Inclusion of the lag
masks proved above ensures the required zeros. Scalar multiplication
commutes with $S,\Gamma$, so the negative first channel still uses
$S\Gamma$ in that order.

Classes are indexed by $\mathcal I=\Z/C\times\Z/n$. A variation
with the prescribed lag and coset acts on one diagonal of this
group. An admissible move need be realized only on its tested
pair. Separation for each pair, including equal classes, follows
from S27. The input and output dimensions per class are
$4pN(u_l)$ and $2|\Lambda(u_l,v_{lh})|$. Both are at most
$D_*$ since $N(u_l)\le65$ and S3(d) gives at most three labels at
a site. Their total difference satisfies \eqref{eq:spare} by
Lemma~\ref{lem:gain}.
\end{proof}

\subsection{Unwrapping and factorization}
Work in the group algebra of $\Z/P$ over $\K$. First choose
coefficients of $\mathcal D,\mathcal C$ independently at the two
delays $2HK+1,2HK+3$ of every lag $0\le K\le\lceil C\kappa+1\rceil$,
in $\mathcal P_K,\mathcal C_K$, respectively. Retain all these
coefficients for the virtual matrices. For the physical factorization
only, work modulo $T^{h_0+1}$. In that quotient
$\mathcal D^2=0$ by the convolution calculation, and $\mathcal C^2=0$
because its support starts strictly above $h_0/2$. As in S36 put
\[
 \X=(1+\mathcal D/2)(1-\mathcal C/2),\qquad
 \Y=(1+\mathcal D/2)(1+\mathcal C/2).
\]
The products $\X(T)\Y(T)$ and $\X(-T)\Y(T)$ equal $1+\mathcal D$
and $1+\mathcal C$, respectively. Their coefficients at the
corresponding signs in \eqref{eq:phys} for $y=0$ vanish.

For a row of \eqref{eq:phys} the winding matrix has entries at
positive input grade $i$ and residue $s$ given by
\begin{equation}\label{eq:winding}
 \left(V^{Ma+o'}G^j\delta^i\Y_{j-i,r_{\rm ph}-s},
 \quad\delta^{j-i}\X_{j-i,r_{\rm ph}-s}\right),
\end{equation}
with negative subscripts zero.

First use the triangular column
change of S16(a) on the physical prefix, replacing the two input series
by $\X(T)Z(T/G)$ and $\Y(T)W(T)$. This preserves the actual row
coefficients of every dependence. The transformed entries use
$1+\mathcal D$ or $1+\mathcal C$ with multipliers
$V^{Ma+o'}G^{j-i}\delta^i$ and $1$. Extend each relation by zeros
to the full virtual row lists in the $n_v$ blocks, using the same
transformed formula with $1+\mathcal D$ and $1+\mathcal C$ throughout.
Later columns vanish on the prefix, so the additional delays cannot
affect a physical relation. No factorization beyond $h_0$ is used.

Discard the last four input grades in each block. A surviving
column from block $i_0$ now feeds block $i_0+K$ at lag $K$ without
any spill into the next block. Encode consecutive even and odd components, in that
order, as in S16(b) by the coefficients of a two-vector polynomial.
The delay offsets 1 and 3 act by
$\left(\begin{smallmatrix}0&1\\ z_1&0\end{smallmatrix}\right)$
and $z_1$ times that matrix, respectively. Evaluating at $z_1=1$
maps the coefficients to the frozen pair by
\[
 (D_1,D_3)\longmapsto
 \big(G^{2HK+1}(D_1+G^2D_3),D_1+D_3\big).
\]
This is invertible because $G^2\ne1$, separately at each lag and
on each residue coset, and likewise for the negative coefficients.
The inputs have degree below $H-2$ and outputs have degree below $H$.
The transformed matrix of S16(b) is affine in the lag parameters.
The preimage of the frozen base is diagonal by class over $\K[z_1]$,
and the indicated variations retain their single diagonals.
Proposition~\ref{prop:frozen} now gives all hypotheses of
Lemma~\ref{lem:account} with $k=\K$ and polynomial variable $z_1$.

\subsection{Eliminating the defect by translations}
\label{sec:shift}
\begin{lemma}\label{lem:translate}
Given any finite set of the indicated pairs $(z,y)$, the same
choice of series makes the matrix \eqref{eq:winding} at radius
$R-3/x$ have independent rows at every one of these pairs.
\end{lemma}
\begin{proof}
First, rows through grade $.17w/2$ are independent by triangularity.
Indeed at a fixed site their number is at most two by S3(e) and
the own-site entries are $(V^{Ma+o'}G^j\delta^j,1)$. For distinct
labels there, $M\Delta a+P\Delta c'\equiv
n(-15\Delta a+29\Delta c')\not\equiv0\bmod b$ by S3(d).
Thus the ratio of the first entries cannot be one, since $V$ has
order divisible by the odd prime $b$.

Fix a pair. Suppose all full row minors at the smaller radius
vanish identically. Specialize the lag parameters to the base plus
the successive variations with multipliers $t_1\cdots t_j$ from
Lemma~\ref{lem:account}. Take a nonzero physical row relation over
the resulting rational function field. For each $0\le t\le H$ shift all its row
coefficients down by $2t$, leaving $a,o'$ unchanged and dropping
grades that are no longer positive. The change in position has norm
at most
\[
 \frac{4H}{w}(1+1.235D/P)
 \le\frac{1+1.235\cdot132}{C\kappa-11}<3/x.
\]
Hence the shifted coefficients are supported on the larger row set.
They give a relation there. To check a column of grade $i$ after the
shift, use the old column of grade $i+2t$. The differences of grades
are unchanged and $\delta^{2t}=1$, so the first-channel sum differs
only by the common factor $G^{-2t}$ and the second is unchanged.
The dropped grades gave zero on that old column. Columns above
$h_0-2t$ have no contributions at all.

Extend all these translates by zero to the virtual rows. They
annihilate the finite polynomial map just described. At every
reduction in the lemma, normalize the \emph{original} relation
by a power of the current indeterminate to obtain a nonzero
reduction. Use this same normalization for all its translates.
Translation and extension by zero are fixed linear operations on
row coordinates, so the reduced vectors are still translates of
the reduced relation. This argument uses that S16(a) changes
columns only. The final original vector is still a physical
relation, now at the base, by polynomial dependence.

By initial triangularity its last occupied grade $J$ satisfies
$J>.17w/2>2H$. Fix one nonzero coordinate there. Its residue
is unchanged under the $H+1$ translations and its block index
drops by at most one. Hence its class $(l,h)$ takes at most two
values. At least $(H+1)/2$ translates retain the top coordinate
in one class. Their projections there are linearly independent,
since their top grades $J-2t$ are distinct. But these projections
annihilate $Y_{(l,h)}$ by Lemma~\ref{lem:account}. Its codimension
is less than $H/2$, a contradiction.

The coefficient spaces use only the physical masks at shift zero.
Take all lags through $\lceil C\kappa+1\rceil$ and ignore unused
ones at a given shift. Each pair therefore imposes a nonempty
Zariski-open condition in the same affine space. Since $\K$ is
infinite the finitely many conditions hold simultaneously.
\end{proof}

\section{The tilted equations and a single shift}
\label{sec:tilt}
We specify how S37--S42 apply with the fractional value of $w$.
For an odd length $N$ write $h_N=(N-1)/2$. For a character $\chi$
of $\Z\times\Z/P$, consider the equations
\begin{equation}\label{eq:conv}
 \sum_{i=0}^J\sum_s \chi(i,s)^E X_{i,s}Y_{J-i,r-s}=0,\qquad
 E=Ma+o,\qquad o=Pc+2r .
\end{equation}
Both constant layers are the identity of the group algebra, and
the variables are the entries at layers $1,\ldots,h_N$.
Rows at radius $\rho'$ have $1\le J\le h_N$, $a,c$ not both even and
\[
 |\TT(a+2J/N,y(J,o))|\le\rho',\qquad
 y(J,o)=o/P+2mJ/(PN).
\]
The derivative is taken only in the positive layers.

\subsection{Remainder blocks}
Use $N=L$, $\chi(i,s)=u^i$ in characteristic 29, and radius
$R_t=1-54/x$. Embed the series from the preceding section as
\[
 X_{bi,s+ki}=\X_{i,s},\qquad Y_{bi,s+ki}=\Y_{i,s}
 \quad(0\le bi\le h_L)
\]
with all other entries zero. Write $J=bj+z$ uniquely with
$|z|\le(b-1)/2$. Then $0\le j\le h_0$. Put $o'=o-2kj$ and recover
$r_{\rm ph}=r-kj\bmod P$ and $c'$ as before. The change of ordinate
is even and
\[
 y(J,o)=o'/P+2Dj/(Pw)+2mz/(PL).
\]
Thus for $j\ge1$ we have a row at radius $R-3/x$ in \eqref{eq:phys} at $y=2mz/(PL)$,
the horizontal error being $|2z/L|<1/w<1/x$.
Products in \eqref{eq:conv} are zero unless $z=0$. In this remainder
$u^{Ebi}=(-1)^{c'i}$ since $M$ is even and $P$ odd. The equations
therefore hold by the two product identities at shift zero.

The derivative splits by remainders. At a site two distinct labels
have differences $|\Delta a|,|\Delta c|\le1$ by S3(d). Hence
\[
 \Delta E\equiv n(-15\Delta a+29\Delta c)\not\equiv0\pmod b .
\]
For $z\ne0$ the entries $(u^{JE},1)$ at the row's own site give
independence up to $2J/L=.17$ by S3(e) and triangularity.
For rows with $j\ge1$ keep the columns $(bi+z,s+ki)$, $i\ge1$,
through layer $h_L$. Since $u^{zE}=V^{Ma+o'}G^j$, the entries agree
with \eqref{eq:winding}. All $1\le i\le j$ occur, with coefficient
layers $b(j-i)\le h_L$, and higher columns would vanish. Thus
fractional $w$ causes no endpoint loss. The possible $j=0$ rows
vanish on these columns and have independent pivots of their own.
Every nonzero remainder has full row rank by
Lemma~\ref{lem:translate}.

\subsection{Shifts}
A letter $(s,v)\in\Z^2$, $s>0$, has displacement
\[
 (\eta,\psi)=\left(2s/N,\; 2(v+ms/N)/P\right).
\]
For clarity, the transport used below is S39. Replace $X_I$ by
$X_I-\sum_\sigma t_\sigma\chi(I-\sigma)^{-2v}X_{I-\sigma}$,
where $\sigma=(s,v)$ and negative layers vanish.
Decreasing the radius by at least the largest displacement norm
preserves the equations. Indeed the added terms use old equations
at $(J-s,a,o-2v)$ with weight $\chi(\sigma)^E$;
an otherwise possible layer-zero term would put a nonzero lattice
label inside the open unit disc, excluded by S3(c).
On differentiating, the input change is unit triangular, and
relations on the new derivative go to old relations by the
transpose of the corresponding equation operation.

First apply just $(1,0)$ with coefficient one. Its displacement
norm is at most $2/L+2\cdot1.235/b<1/x$. At radius $R'_t=1-55/x$
the new relation $\mu$ maps to
$\Gamma_{J,a,o}=\mu_{J,a,o}-u^E\mu_{J+1,a,o}$, extending by zero.
The projection of $\Gamma$ to the nonzero remainders determines $\mu$.
Otherwise the top nonzero layer of a kernel element must be a multiple
of $b$, and the same occupied $(a,o)$ persists down the preceding
$b-1$ layers. The two extreme ordinates differ by
$2M(b-1)/(PL)>1.70$, which is impossible since they lie in $(-.85,.85)$.
As every nonzero
remainder has independent rows, the projection of any old relation
to these blocks vanishes. Thus the new relation is zero. We have
obtained a regular point over a finite extension of $\F_{29}$ at
radius $R_0=R'_t=1-55/x$, with only the single shift.

\section{Specialization and transfer to exact codes}
\label{sec:transfer}

\subsection{The lift for a prime-power modulus}
Choose a prime $4^U<\varpi<2\cdot4^U$ by Bertrand's postulate. Put
\[
 q=P\varpi,\quad \rho=\exp(-2\pi\ii/q),\quad
 m\bm+P\gamma=1,\quad
 \alpha=\rho^{\varpi\bm},\quad
 \mathfrak b=P\left\lceil\frac{\varpi}{PL}\right\rceil,\quad
 z_0=\rho^{\mathfrak b}.
\]
Here $\bm,\gamma$ are integers, since $m$ is a unit modulo $P$.
The orders of $\alpha,z_0$ are $P,\varpi$, respectively.
Use \eqref{eq:conv} over $\C$ with $N=L$ and
$\chi(I,S)=z^I\alpha^S$. Denote by $D(V)$ the derivative in
which every first-channel entry in row $(J,a,o)$ is multiplied by
$V^E$.

\begin{lemma}\label{lem:lift}
At $z=z_0$ there is a solution at $R_0$ with $D(1)$ of full row
rank. Its entries belong to a field $\mathsf E$ containing $\rho$
of degree less than $q^2$ over $\Q$. Their conjugates have modulus
at most $2^{2q^2}$ and they have a common integral denominator less
than $2^{q^3}$.
\end{lemma}
\begin{proof}
We verify the arithmetic changes to S43. The cyclotomic polynomial
is now
\[
 \Phi_P(X)=\sum_{j=0}^{28}X^{jP/29}.
\]
It takes the value 29 at 1 and reduces to
$(X-1)^{\vphi(P)}$ in characteristic 29. Consequently
$\Z[\alpha]/(1-\alpha)=\F_{29}$ and
$(1-\alpha)^{\vphi(P)}\in29\Z[\alpha]$. Adjoin a root of a monic
lift of the defining polynomial of the finite field obtained in
Section~\ref{sec:tilt}. The resulting ring is finite free over $\Z$,
has the required residue field, and the intersection of the powers
of $(1-\alpha)$ is zero. Lift $u$ and the free coordinates arbitrarily.
The invertible minor permits lifting the remaining coordinates
successively modulo all powers of $1-\alpha$. Inverting $z$ and
the minor in the coordinate algebra still leaves a nonzero algebra
over $\Q(\alpha)$, as a nonzero scalar cannot vanish in all these
reductions. This gives a regular complex point before prescribing $z$.

For clarity, the size estimates in the eliminant argument of S43
depend on four inputs. The number of variables is $P(L-1)<U$.
Each equation has at most $U$ monomials of degree at most two
in these variables. We have $|E|\le2M+.85P+|m|<4U$, so each
exponent of $z$ is bounded by $4Uh_L<U^3$ in absolute value.
Finally the least coefficient $\ell^1$-norm of representatives
of degree below $P$ in $\alpha$ bounds every conjugate and is
submultiplicative by reduction modulo $\alpha^P-1$.
None of these assertions requires $P$ prime.

In particular the same cubic perturbation of the pivot equations
in S43 gives eliminants for the pivot coordinates and the reciprocal
of the rescaled pivot determinant, of degree in the free parameters
and $z$ and log coefficient norm at most $U^5 3^{m_0}$, where
$m_0<U$ is the number of rows. The degree of the product of their
leading coefficients is below $\varpi-1$, since $U^7 3^U<4^U-2$.
As $P,\varpi$ are coprime, $z_0$ has degree $\varpi-1$ over
$\Q(\alpha)$. Thus that product remains nonzero as a polynomial
in the free parameters, which can be specialized in
$\{0,\ldots,\varpi\}$ while avoiding its zeros.
The continuation step of S43 applies on the complement of the
leading-coefficient locus and $z=0$. In particular the reciprocal
eliminant prevents a limit from losing regularity. The bounds of
S43 on extension degree, conjugates and denominator now apply with
the same $q,U$, proving the lemma.
\end{proof}

\subsection{Fine layers}
Use $N=\varpi$ and the character $\chi(i,s)=\rho^{\mathsf d(i,s)}$
with $\mathsf d(i,s)=i+\varpi\bm s\bmod q$.
Insert the coarse arrays at multiples of $\mathfrak b$ with unchanged
residues and set the remaining coordinates to zero.
Write $j=\mathfrak b J+l$ with $-\mathfrak b/2<l\le\mathfrak b/2$.
Since $\varpi>2PL^2$, we have $\mathfrak b h_L\le h_\varpi$
and $0\le J\le h_L$ for $0\le j\le h_\varpi$. The displacement
from the corresponding coarse position is
\[
 \left(2j/\varpi-2J/L\right)(1,m/P),\quad
 |2j/\varpi-2J/L|\le(\mathfrak b+PL)/\varpi<2/L .
\]
Its norm is less than $1/x$. The inserted arrays solve
\eqref{eq:conv} at $R_1=R_0-4/x$, by vanishing off the insertion
layers and the identity
$\chi(\mathfrak b I,S)=z_0^I\alpha^S$.

As in S44, rows with $2j/\varpi\le .03$ are independent because
$\mathsf d(j,r)\equiv j\bmod\varpi$ and
$0<|\Delta E|\le8U<\varpi$ at a two-label site.
For $J\ge1$ a remainder block is a restriction of $D(\rho^l)$
on the columns of positive coarse index, with only later zero
columns omitted. The case $J=0$ uses the independent early pivots.
A full minor nonvanishing at $V=1$ has Laurent span at most
$8U^2$ by the bound on $E$. The order of vanishing of this minor
at any nonzero $V$ bounds the row defect there, by S4.
The $\rho^l$ are distinct, so the total defect is at most $8U^2$.

Set $\eta=\min\{1/x,1/(2P)\}$ and use the S45 letters $(s,1)$ with
\[
 P\eta/2\le1+ms/\varpi\le P\eta .
\]
There are at least $\varpi P\eta/(2|m|)-1>8U^2$ of them, since
$\eta\ge1/(2U)$ and $|m|<U$. By \eqref{eq:bounds},
$|m|\eta>10^4$, so $0<s<\varpi/|m|$, the vertical displacements
lie in $[\eta,2\eta]$ and the horizontal displacements are less than
$\eta$. The slopes are distinct and the travel bound of S21 is
at least $(.015|m|-1)\eta>1.70$. As in S45 the letter count
therefore exceeds the dimension of the possible relation space.
Thus at $R_2=R_1-12/x=1-71/x$ the filtered solution has generically
independent rows. A full minor has degree below $q$ in the filter
parameters, so they can be taken in $\{0,\ldots,2q\}$.

\subsection{Centered equations}
For the change of coordinates in S46 take
\[
 J_{\rm f}=\begin{pmatrix}m&-P\\q\gamma&q\bm\end{pmatrix},
 \quad T_{\rm f}=\TT J_{\rm f}^{-1}.
\]
The determinant of $J_{\rm f}$ is $q$. The map
\[
 (j,a,o)\longmapsto e=(ma-o,\ q\gamma a+\varpi\bm o+2j)
\]
parametrizes the labels for $|j|\le h_\varpi$ and $a,o$ not both
even. Indeed $2j\equiv e_2\bmod\varpi$ determines $j$ uniquely
and the linear part in $(a,o)$ has odd determinant $\varpi$.
It gives $e_1=-E$, $e_2\equiv2\mathsf d(j,r)\bmod q$ and
$J_{\rm f}^{-1}e=(a+2j/\varpi,y(j,o))$.
The covering radius of $2T_{\rm f}\Z^2$ is at most
\[
 1/|m|+1/\varpi+1.235|m|/(P\varpi)<1/x .
\]
To see this, approximate $(z,y)$ in the preimage plane by choosing
$r$ with $|(Py-2r)/m-z|\le1/|m|$ and then choosing $2j/\varpi$
nearest to $(Py-2r)/m$. These two choices give the point
$(2j/\varpi,2mj/(P\varpi)+2r/P)$ of $J_{\rm f}^{-1}2\Z^2$.

We detail the remaining dependence on $P$ in the real correction
of S47. The set of centered labels at radius $R_2$ consists of the
positive layers, their negatives, and the layer $j=0$ with $r\ne0$
satisfying the same disc test. The fine coordinates are sums of at
most $q+1$ coarse terms with integer multipliers bounded by $2q$
and phases in $\Q(\rho)$. Thus they have conjugate bound $2^{3q^2}$
and the same common denominator. The determinant norm argument of
S47 gives a right inverse of norm below $2^{5q^6}$ on the positive
layers. Indeed across all embeddings an invertible minor cleared
of denominators has fewer than $q^3$ singular values, all bounded
by $2^{2q^3}$, with product at least one.

In the Fourier coordinates of S47 use $\epsilon^i X_{i,s}$ at
$-\mathsf d(i,s)$ and $\epsilon^i\overline{Y_{i,s}}$ at
$\mathsf d(i,s)$ for $i>0$. At layer zero put 1 at the origin and
introduce free coordinates initially zero elsewhere. This is a
bijection of the coordinate indices since $\bm$ is a unit modulo
$P$. Use one from each pair of opposite zero-layer residues.
After division by $\epsilon^j$ and a unit phase the constant terms
in $\epsilon$ of the Weyl equations are \eqref{eq:conv} on positive
layers, with the corresponding free entries in layer zero.
Indeed equality in $|i_1|+|i_2|\ge j$ for the two paired Fourier
indices requires $i_1=-i$, $i_2=j-i$, $0\le i\le j$, as
$\varpi-j>j$.

At layer zero two rows at a residue have linear parts $(c_\nu,1)$
in the two paired coordinates, one conjugated, with
$c_\nu=\rho^{E_\nu\varpi\bm r}$. Their ratio is
$\exp(2\pi\ii\,\Delta a\,r/P)$. By S3(d,e) we have $\Delta a=\pm1$.
Even for a nonunit $r\ne0$ this ratio differs from 1 by at least
$4/P$. Thus $P$ bounds the zero-layer inverse norm. For the full
triangular linearization a sufficient bound is
\[
 P+2^{5q^6}\big(1+2P\sqrt q\,(\|v_*\|+1)\big)\le B=2^{6q^6},
\]
where $\|v_*\|\le\sqrt q\,2^{3q^2}$ for the initial variables.
The Cauchy--Schwarz and correction estimates of S47 are unchanged,
with $\epsilon=B^{-8}$. They yield an exact zero with inverse norm
at most $2B$ for the scaled real equations. Undoing the scaling,
complexifying to include \emph{both} signs of every label and
normalizing the vector cost at most $2\epsilon^{-h_\varpi}$ together.
In particular the centered two-block matrix of \GZ{} at $(1,1)$
has a right inverse of norm at most
\[
 4B\epsilon^{-h_\varpi}<2^{30q^7}.
\]

\subsection{The length and its interpolation}
We now have the centered unit vector of Corollary 42 of \GZ{}
with odd period $q$, radius $s_0=R_2$ and
$|\det T_{\rm f}|=3\pi/(8q)$. Set
$s=1-72/x$ and $r=1-76/x$. The covering radius is at most
$s_0-s$, and $1000/(s-r)=250x\le q^{1/40}$. Also
\[
 9\log_2 q<18U+9(1+\log_2 P)<19U.
\]
By \eqref{eq:U} we have $19U<1.2\cdot10^{22}B(x)x^{8/3}$.
Thus \eqref{eq:threshold} suffices. This proves the assertion at
$3t(t+1)+1$. For example $x=1000$ gives $r=.924$ for
$\log_2 t\ge4.8\cdot10^{46}$.

For sufficiently large $t$, take
$x=\floor{(\log_2 t/(2.88\cdot10^{23}))^{3/11}}$.
This gives the asserted rate, since $B(x)=24x$ eventually.
For a target $k$, take $t=\lceil k(1+A/(\log_2 k)^{3/11})\rceil$
with a sufficiently large fixed $A$. This gives the upper bound
on the minimum length.

For the all-length assertion, the transfer proof in Appendix B
of \GZ{} works unchanged for every odd length $N'$ satisfying
\begin{equation}\label{eq:range}
 3t^2\le N'\le 3t^2+6t .
\end{equation}
Here are the checks for this use of the proof. In B.1 the moments,
reflection and even/odd split use the actual length, odd for the
reflection. In the estimates (42) one needs $3t^2\le N'\le4t^2$.
In the norm comparison following (57) the needed relative error
is $0\le N'/(3t^2)-1\le2/t$. These follow from \eqref{eq:range}
for $t\ge6$. The taper, inverse and final correction estimates
then use the same bounds. In particular the final run of weights
off the taper roots exists using the lower bound on $N'$.

Given $N$, take the least positive $t$ with $N+1\le3t^2+6t$.
Then $N>3t^2-4$. Take the least odd integer $N'$ at least
$\max\{N,3t^2\}$. It satisfies \eqref{eq:range} and
$d'=N'-N\le4$. For large $N$ the preceding result applies
at $N'$. Project the last $d'$ qubits onto a computational basis
string having positive probability on one codeword. Compression of
the string projector to the code is a positive scalar times the
identity, so the partial inner product, rescaled, is an isometry.
Its image remains symmetric. For any operator on at most $2k-d'$
remaining qubits, tensoring with the string projector gives an
operator on at most $2k$ qubits of the original $k$-error code.
Hence the image corrects at least $k-\lceil d'/2\rceil$ errors.
As $t=\sqrt{N/3}+O(1)$ this proves the remaining claim.
\proofend

\section{A bound at every target index}
\label{sec:uniform}

The rate proof above requires very large lengths. We now improve
the uniform $9/10$ in Corollary 17 of \GZ{} by a different argument.

\begin{theorem}\label{th:uniform}
Assume the short certificates of Theorems 12 and 16 of \GZ. For every
positive integer $t$ there is a permutation-invariant qubit code of
length $3t(t+1)+1$ correcting at least $\lceil269t/298\rceil$ errors.
\end{theorem}

Here $269/298=0.90268456\ldots$. Our contribution is a finite set of
intermediate constructions. We combine Li's phase method
\cite{li} and the interpolation criterion of Souvage \cite{lb} with the positive interpolation
criterion of \GZ{}, Section 4 and Appendix A. We allow the two gaps
to differ. We interpolate with an odd number of nodes, so that the
polynomial itself has even degree. A probability bound for the
interpolation error replaces a bound by the entire product.

Put $k=\lceil269t/298\rceil$ and $n=3t(t+1)+1$. For $t\le270$ the
two cited theorems give ratios at least $194/201$ through 248 and
$47/50$ thereafter. For $t\ge510$ use Theorem 15 of \GZ{}, since
$(.9069475-269/298)t\ge2.15$. For $271\le t<510$ apply Theorem 14
of \GZ{} whenever $(2k+1)g_0\le n$, where $g_0$ is the least odd
integer at least $240000000000k/131608602841+2.9$. This accounts
for 177 of the 239 indices. The remaining 62 use the following proof.
Only this section uses the symbols $k,n,q,a,b,m,R$ in the new meanings.

\subsection{A pair of interlaced progressions}

Choose integers $q,a,b$ with $k<a<2k$, $k<q-a<2k$,
$0\le b<q-a$ and $n=2b+kq+a$. On the support
\[
 \mathcal S=\{b+jq,b+jq+a:0\le j\le k\}
\]
assign squared moduli proportional to $1/D_w$ at weight $w$, where
$D_w=\prod_{u\in\mathcal S\setminus\{w\}}|w-u|$. Use the normalized
Dicke vectors, one codeword on each progression. The two norms agree
and the diagonal tests through degree $2k$ agree by the leading
coefficient of Lagrange interpolation on the $2k+2$ sites. Indeed
the signs of the denominators alternate. Distinct sites on one
progression are farther than $2k$ apart. Only consecutive sites
on opposite progressions can interact, since $q>2k$.

Consider the edges of type $e=0,1$ separately. Write
\[
 m=k-e,\quad (g,B)=
 \begin{cases}
 (a,b)&e=0,\\
 (q-a,b+a)&e=1.
 \end{cases}
\]
The lower endpoints are $w=B+qj$, $0\le j\le m$. By the Dicke
matrix element calculation of \cite[Section 3]{lb} or
\cite[Proposition 5]{gz}, it suffices to choose phases for the
edge amplitudes, of squared moduli proportional to
\begin{equation}\label{eq:edge}
 \frac{\binom{w+g}{g}\binom{n-w}{g}}{D_w D_{w+g}},
\end{equation}
so they annihilate every polynomial in $j$ of degree at most $2k-g$.
The two orientations enter separate cross terms. All edge phases can
be set independently, since the consecutive sites form a path.

Set $\alpha=a/q$. The expression in \eqref{eq:edge} is a positive
constant times $\binom mj^2 f((2j/m-1)^2)$ with
\[
 f(y)=\prod_{z\in\mathcal Z}(1-y/z^2).
\]
Take the following multiset $\mathcal Z$.
\begin{itemize}
\item Include $z=1+2(B+i)/(qm)$ for $1\le i\le g$, omitting
$i=q-B$ if $e=1$. This is the finite list.
\item Include $z=1+2(\gamma+l)/m$ for $l=0,1,\dots$ for each
$\gamma=1-\alpha,1+\alpha$ when $e=0$, or
$\gamma=1+\alpha,2-\alpha$ when $e=1$.
\end{itemize}
To verify the formula, pair the two binomial products using
$n=2B+qm+g$. These yield the finite list before omission. Up to
constant factors the two $D$ terms together equal
\[
 \prod_{\gamma\in C_e}\Gamma(j+\gamma)\Gamma(m-j+\gamma),\qquad
 C_0=(1,1,1-\alpha,1+\alpha),\quad
 C_1=(1,2,1+\alpha,2-\alpha).
\]
This follows by multiplying the distances along the same progression
and to the other progression on either side. Removing $\binom mj^2$
from the amplitude square cancels the terms at $1,1$ for $e=0$.
For $e=1$ the extra factor $1/((j+1)(m-j+1))$ cancels the finite
factor at $z=1+2/m$, since $1\le q-B\le g$. Each remaining
reciprocal gamma pair gives the stated infinite product by taking
the ratio at $j+1$ and $j$, as in Lemma 28 of \GZ.

It therefore suffices to obtain a polynomial $H>0$ on $[0,\infty)$
of degree at most $N=m-(2k-g+1)$ agreeing with $f$ at the distinct
nodes $((2j-m)/m)^2$. Indeed $H(x^2)=|A(x)|^2$ for real $x$ with
a complex polynomial $A$ of degree at most $N$, by conjugate root
pairing. The amplitudes $(-1)^j\binom mj A(2j/m-1)$ have the
required moments by the $m$th finite difference.

\subsection{An even-degree interpolant}

Let $M$ be the largest odd integer at most $N+1$. Among the
$\lfloor m/2\rfloor+1$ distinct nodes take the smallest
$s=2(\lfloor m/2\rfloor+1)-M$ once and all others twice.
Write the resulting list as $v_1\ge\cdots\ge v_M$, and put
$D(y)=\prod_{i=1}^M(y-v_i)$. Take the unique polynomial $H$ of
degree below $M$ matching $f$, including derivatives at the double
nodes. Our data have $m\ge240$, $s\ge2$ and the two largest nodes
doubled. Each finite root parameter satisfies
$1+2/(qm)\le z\le1+3/m$, with $q\le4m$. Both tail parameters
$\gamma$ are at least $1/3$.

Write $c_j=(-1)^j f[v_1,\ldots,v_{j+1}]$ and
$c_M(y)=(-1)^M f[v_1,\ldots,v_M,y]$ for signed divided
differences. For $0\le y\le1$ these numbers are positive by
alternating derivatives. Newton interpolation gives
\[
 H(y)=\sum_{j=0}^{M-1}c_j\prod_{i=1}^j(v_i-y),\qquad
 H(y)=f(y)+c_M(y)D(y).
\]
All product arguments follow first for finite truncations with
sufficiently many factors, then by locally uniform convergence with
derivatives.

\paragraph{To the right of one.}
For $0\le j\le M-2$,
\begin{equation}\label{eq:coef}
 (j+1)c_{j+1}\ \ge\ \frac{g-e-j}{(1+3/m)^2}\,c_j.
\end{equation}
In fact the pointwise ratio of successive absolute derivatives of
$f$ on $[0,1]$ is at least $(g-e-j)/(1+3/m)^2$. In the product
rule each differentiated term leaves at least $g-e-j$ unused finite
factors, each with absolute logarithmic derivative at least
$1/(1+3/m)^2$. Use the Hermite--Genocchi formula, which integrates the signed
$j$th derivative over a simplex of barycentric combinations of the
arguments. It preserves this inequality. In detail, shifting all
arguments by the same amount shows that the
divided difference of the signed first derivative equals the sum
obtained by repeating one of the $j+1$ nodes in turn, with signs
chosen positive. Each such term is at most $c_{j+1}$, since the signed derivatives decrease on
$[0,1]$ and $v_{j+2}\le v_{j+1}$.
This gives \eqref{eq:coef}.

For odd $3\le j\le M-2$ we check
\[
 (g-e-j)(m^2-(m-j+1)^2)>(j+1)(m+3)^2 .
\]
Since $v_{j+1}\le(1-(j-1)/m)^2$, the term of index $j+1$ in
the Newton sum dominates the preceding negative term for $y\ge1$.

For the first three terms put $u=1-v_3=1-(1-2/m)^2$. We have
$c_1/c_0=\sum_z1/(z^2-1)\le3m^3$. Indeed at most $2m$ finite
terms contribute at most $qm/4\le m^2$ each. Each infinite sequence
contributes at most $3m/4+m^2/2$, by bounding the first term
and summing $m^2/(4l^2)$ for $l\ge1$ with $\sum l^{-2}<2$.
There are at least $m$ finite terms and for them $z^2-1\le7/m$.
Since $u\ge3/m$ it follows that
\[
 1+u c_1/c_0+u^2 c_2/c_0=f(1-u)/f(1)
 \ge(10/7)^m>1+3m^3+9m^6 .
\]
Thus $c_1^2<4c_0 c_2$ and the initial quadratic is positive.
This proves positivity on $[1,\infty)$.

\subsection{The size of the signed remainder}

Put $R=13/125$ and $Z=1+R$. For $v\in[0,1]$ let $G_v$ be geometric
on the nonnegative integers with ratio $(1-v)/Z$. Take independent
copies for each occurrence. Let $W$ be the sum of independent
Bernoulli variables of probabilities $Z/(z^2+R)$ over $\mathcal Z$,
independent of the geometric variables. The sum is finite almost
surely, since the probabilities are summable. Then
\begin{equation}\label{eq:prob}
 \frac{c_M(y)|D(-R)|}{f(-R)}
 =\frac Z{R+y}\Pr\left(W=M+G_y+\sum_{i=1}^M G_{v_i}\right).
\end{equation}
To see this, $f(1-Zs_1)/f(-R)=\mathbb E s_1^W$.
The signed divided difference of order $M$ of $(1-y)^l$ at the
$M+1$ arguments $v_1,\ldots,v_M,y$ is zero for $l<M$. Otherwise it
is the sum of all monomials of degree $l-M$ in
$1-v_1,\ldots,1-v_M,1-y$, with one term per exponent vector.
This follows by the divided difference recurrence or by expanding
$1/(1-(1-y)s_1)$. Multiplying by the geometric normalizing
factors gives \eqref{eq:prob}.

Let $\nu_i=Z(1-v_i)/(R+v_i)^2\le103$ and take a positive integer
$l$ with $206l\le\sum_i\nu_i$. The probability in \eqref{eq:prob}
is at most
\[
 \mathcal B_l=\frac{10}{203\cdot4^{l-1}}
 \sum_{j=0}^{l-1}\frac{\binom{2j}j\binom{2l-2-2j}{l-1-j}}{413^j}.
\]
Indeed Fourier inversion on the integers bounds every point mass of
$\sum_i G_{v_i}$ by the average over $[-\pi,\pi]$ of
$\prod_i (1+4\nu_i\sin^2(\theta/2))^{-1/2}$.
By concavity of $\log(1+4v\sin^2(\theta/2))$ on $[0,103]$, this is
bounded pointwise by $(1+412\sin^2(\theta/2))^{-l}$.
Substitution $u=\sqrt{413}\tan(\theta/2)$ and integration of the
binomial expansion of $(1+u^2/413)^{l-1}/(1+u^2)^l$ give the displayed
sum with $1/\sqrt{413}$ in place of $10/203$. Convolution with the
other variables cannot increase the maximum mass.

\subsection{Exact finite verification}

Only the intervals in $[0,1]$ with $D<0$ require a check. All lie
in $[0,1/4]$. On each such interval $[a_1,a_2]$, choose an interior
rational $c$ and write $L=\sum_i1/(c-v_i)$. We verify at both endpoints
$y=a_1,a_2$ the strict inequality
\begin{equation}\label{eq:endpoint}
 \frac{Z\mathcal B_l |D(c)|}{|D(-R)|}
 <(R+y)\frac{f(y)}{f(-R)}\exp(-(y-c)L).
\end{equation}
The logarithm on the right is concave, and
$\log|D(y)|\le\log|D(c)|+(y-c)L$. This proves
$c_M(y)|D(y)|<f(y)$ throughout the open interval. The endpoints
are covered too, including the possible endpoint zero with $D(0)<0$.

The same rule supplies all 62 witnesses. Take $q$ to be the largest
odd integer at most $2n/(2k+1)$. Of $(q-1)/2$ and $(q+1)/2$ choose
the unique $a$ congruent to $n-kq$ modulo two. Set $b=(n-kq-a)/2$.
For example, $t=286$ gives $(k,q,a,b)=(259,947,474,250)$.

The checker \texttt{verify\_pairs.py} checks the spacing conditions
and both orientations. It takes $l$ to be the floor of
$\sum_i\lfloor1000\nu_i\rfloor/206000$ and chooses $c$ on the mesh
$1/(2^{18}m^2)$ by a bisection heuristic. Only the certified endpoint
inequalities matter. All computations use integers or fractions. For the product
ratio keep the finite factors and the first $m$ terms in each infinite
sequence. For one remaining tail put $z_0=1+2(\gamma+m-1/2)/m$.
The negative logarithm of its ratio is bounded above by
\[
 \frac m2\left(\frac{R+y}{z_0}+
       \frac{y^2}{6z_0(z_0^2-y)}\right).
\]
Indeed each summand is at most
$(R+y)/z^2+y^2/(2z^2(z^2-y))$. This majorant is convex in $z>1$
by expansion in inverse powers. Bound each term by its cell average,
then integrate using $(1-y/z^2)^{-1}\le(1-y/z_0^2)^{-1}$.
Combining the tail bounds and an upward rounding of $(y-c)L$ gives
a number $A$ in the negative exponential. The code bounds
$\exp(-A)$ below by $(1-A/2^{32})^{2^{32}}$, checking a positive base
and rounding down at every squaring. All 6406 endpoint inequalities
pass. The least certified ratio of right to left is greater than
$1.115$, at $t=286$, $e=1$. This proves
Theorem~\ref{th:uniform}.\proofend

\clearpage
\section*{Reproducibility and contributions}

The \href{https://github.com/dsouvage/permutation-invariant-code-rates/tree/65c441215a90de5cf474830783542246b54824ac}{companion repository, revision \texttt{65c441215a90}},
contains the verification code. Run \texttt{python3 -IB checks.py}
for the arc, primes and parameter bounds and
\texttt{python3 -IB verify\_pairs.py} for Theorem~\ref{th:uniform}.
Neither command uses external data. Instructions in
\texttt{arithmetic/} identify the separate inputs from \cite{gz} by
digest and describe how to replay both computations.
The short-code replay uses the original verifier for $1$--$100$
and $192$--$270$, and a tiled integer residual calculation for
$101$--$191$. These checks retain the earlier reduction to
contraction inequalities. A floating-point inverse only supplies
a candidate for the residual test.

\paragraph{Scope of the formal proofs.}
Lean checks the dimension accounting and termination in
Lemma~\ref{lem:account} under the rank hypotheses, and the
translation and projection arguments in Lemma~\ref{lem:translate}
under the table and dimension hypotheses. Instructions and the
axiom audit are in \texttt{lean/}. The pilot computation,
analytic estimates, specialization and quantum-code construction
are outside this formalization.

\paragraph{Contributions.}
Dylan Souvage directed the research. OpenAI Codex (GPT-6) developed the
residue refinement, rank argument, proof and checks. An independent
Codex worker identified the conservation law for the two ranks and
checked the source deletion argument. Other Codex checks covered
the class geometry, the transfer and the finite argument.
Kiro Crew
using Claude Haiku 5.5 checked the scaling of the earlier rank loss.
Gemini was consulted about an alternative rank question. No result
here relies on its response. The pilot computation and the original
transfer construction are due to Grishin and Zabokritskiy.
The finite argument uses Li's phase equations, the interpolation
method of \cite{lb} and the product representation in \cite{gz}.
Kiro Crew also checked the obstruction to applying
Theorem 14 of \GZ{} at $t=300$, $k=271$. The accompanying integer
checks are separate from the analytic proof.

\end{document}